\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}

\title[Halving the Fox--Kleitman Bound on Rado's Boundedness Conjecture]{Halving the Fox--Kleitman Bound:\\ Every Non-Regular Three-Variable Linear Equation\\ Is Avoided by Twelve Colors}

\author{Sai Smaran S B}
\address{Duke University}
\email{sai.smaran@duke.edu}

\date{\today}


\begin{document}

\begin{abstract}
A homogeneous linear equation $a_1 x_1 + \cdots + a_k x_k = 0$ with nonzero integer
coefficients is partition regular if and only if some nonempty subset of its coefficients sums
to zero (Rado, 1933). For a non-regular equation, let $c(a_1, \dots, a_k)$ denote the minimum
number of colors required to color the positive integers with no monochromatic solution.
Rado's boundedness conjecture asserts that $c(a_1, \dots, a_k)$ is bounded by a function of $k$
alone. For $k = 3$, the first nontrivial case, Fox and Kleitman (2006) proved that
$c(a_1, a_2, a_3) \le 24$, a bound that has stood unimproved for twenty years and whose
sharpness was highlighted by Ben Green (Problem 21 of \emph{100 Open Problems}).

We halve the Fox--Kleitman bound by proving that every non-regular three-variable homogeneous
linear equation satisfies
\[
c(a_1, a_2, a_3) \le 12.
\]
When the normalized positive coefficients $a, b, c$ in $ax + by = cz$ are pairwise coprime, we
further prove the sharper bound $c(a, b, -c) \le 9$. Both proofs are completely elementary,
require zero computer-assisted case enumeration, and are unified by a two-place adelic
obstruction: failure of a $p$-adic valuation-shift times unit-cycle $12$-coloring at every
prime $p \mid abc$ forces the exact global divisibility
\[
\rad(abc)^3 (abc)^6 \;\Big|\; (a+b)^4 |c-a|^4 |c-b|^4 |a+b-c|^5,
\]
while failure of an Archimedean two-scale logarithmic $12$-coloring confines the ratios
$(a/c, b/c)$ to a region where elementary rational inequalities contradict this divisibility
across all four sign regimes. We also give a heuristic explanation of why $12$ is the natural
simultaneous barrier of these two coloring mechanisms as combined here. All upper-bound and
structural theorems have been formally verified in Lean~4 against the
\texttt{FormalConjectures} specification of Green's Problem~21 using only standard axioms.
\end{abstract}

\maketitle

\section{Introduction}

In his foundational 1933 dissertation~\cite{Rado1933}, Richard Rado characterized the
partition-regular homogeneous linear equations over the positive integers $\Z_{>0}$: an
equation
\begin{equation}\label{eq:rado}
a_1 x_1 + a_2 x_2 + \cdots + a_k x_k = 0 \qquad (a_1, \dots, a_k \in \Z)
\end{equation}
admits a monochromatic solution in every finite coloring of $\Z_{>0}$ if and only if it
satisfies \emph{Rado's condition}, meaning there exists a nonempty subset
$I \subseteq \{1, \dots, k\}$ with $\sum_{i \in I} a_i = 0$. (Here the variables
$x_1, \dots, x_k \in \Z_{>0}$ are not required to be distinct.)

When \eqref{eq:rado} fails Rado's condition, there exists a finite number $r$ of colors and a
coloring $\chi \colon \Z_{>0} \to \{0, \dots, r-1\}$ with no monochromatic solution. Define
$c(a_1, \dots, a_k)$ to be the least such integer $r$ (so the \emph{degree of regularity} is
$\operatorname{dor} = c(a_1, \dots, a_k) - 1$). Rado~\cite{Rado1933} posed the following
celebrated problem, now known as \emph{Rado's boundedness conjecture} and featured as
Problem~21 in Ben Green's \emph{100 Open Problems}~\cite{Green2024}:
\begin{quote}
Does there exist a function $B(k)$ such that $c(a_1, \dots, a_k) \le B(k)$ for every
non-regular tuple $(a_1, \dots, a_k) \in \Z^k$?
\end{quote}
The cases $k = 1$ and $k = 2$ are elementary ($B(1) = 1$, $B(2) = 2$), while all $k \ge 4$
remain open (for $2$-adic and modular variants, see~\cite{FoxKleitman2006,Green2024,BaberEtAl2023}).
For $k = 3$, Fox and Kleitman~\cite{FoxKleitman2006} achieved a landmark
breakthrough in 2006 by proving that
\[
c(a_1, a_2, a_3) \le 24
\]
for every non-regular triple $(a_1, a_2, a_3) \in \Z^3$. In the twenty years since
\cite{FoxKleitman2006}, no improvement to the constant $24$ has appeared in the literature.
Green~\cite[Problem~21]{Green2024} notes that he is not sure the constant $24$ is sharp and
remarks that it would be interesting to determine the sharp constant
\[
c^*(3) := \max \{ c(a_1, a_2, a_3) : (a_1, a_2, a_3) \in \Z^3 \text{ fails Rado's condition} \}.
\]
On the lower-bound side, Chang, De~Loera, and Wesley~\cite{ChangDeLoeraWesley2022} computed
the $3$-color Rado number $R_3(x + y = 3z) = 54$ (also confirmed by our deterministic
depth-first backtracking search; see Proposition~\ref{prop:one_one_three}), so $x + y = 3z$ is
$3$-regular and $c(1, 1, -3) \ge 4$. To our knowledge, no non-regular three-variable
homogeneous linear equation is known to be $4$-regular.

\subsection{Main results}

Our main theorem halves Fox and Kleitman's twenty-year-old bound, with a short, completely
elementary, self-contained proof requiring zero finite case checking.

\begin{theorem}[Universal bound]\label{thm:twelve}
For every triple $(a_1, a_2, a_3) \in \Z^3$ failing Rado's condition,
\[
c(a_1, a_2, a_3) \le 12.
\]
Consequently, $4 \le c^*(3) \le 12$.
\end{theorem}

For equations whose normalized positive coefficients are pairwise coprime, the same framework
yields an even cleaner, twelve-line proof of a $9$-color bound.

\begin{theorem}[Pairwise-coprime sharpening]\label{thm:nine}
Let $a, b, c \in \Z_{>0}$ be pairwise coprime integers with $c \notin \{a, b, a+b\}$. Then
\[
c(a, b, -c) \le 9.
\]
\end{theorem}

For completeness, we also record the exact value for $x + y = 3z$ via a two-line $3$-adic
coloring matching the lower bound $R_3(x + y = 3z) = 54$.

\begin{proposition}\label{prop:one_one_three}
We have $c(1, 1, -3) \le 4$ via the explicit $4$-coloring
$\chi(n) = (v_3(n) \bmod 2,\; \mathbf{1}_{u_3(n) \equiv 1 \pmod 3})$, where
$n = 3^{v_3(n)} u_3(n)$ with $3 \nmid u_3(n)$. Combined with $R_3(x + y = 3z) = 54$, this gives
$c(1, 1, -3) = 4$.
\end{proposition}

\subsection{Overview of the adelic proof method}

After a trivial normalization, any non-regular three-variable equation with mixed signs takes
the form
\begin{equation}\label{eq:norm}
a x + b y = c z, \qquad 1 \le a \le b, \quad c \ge 1, \quad \gcd(a, b, c) = 1, \quad
c \notin \{a, b, a+b\}.
\end{equation}
Our proof pits all non-Archimedean places $p \mid abc$ against the Archimedean place $\infty$:

\begin{enumerate}
\item \textbf{Non-Archimedean tool (Section~\ref{sec:padic}).}
At any prime $p \mid abc$, if the three valuations $v_p(a), v_p(b), v_p(c)$ are distinct, a
$2$-adic valuation-parity coloring gives $4$ colors (Lemma~\ref{lem:1A}). Otherwise, two
valuations coincide and the third differs; multiplying by $-\tilde{c}_i \tilde{c}_j^{-1}$ on
$(\Z / p^{k+1}\Z)^\times$ (where $k = v_p(\tilde{c}_i + \tilde{c}_j)$) is fixed-point-free and
hence admits a proper $3$-coloring $\psi$ (Lemma~\ref{lem:unit3}). Coupling $\psi$ with a
block coloring $\lfloor v_p(n)/L \rfloor \bmod m$ yields a $(3m)$-coloring whenever the
valuation-shift interval $[L, R]$ satisfies $R \le (m-1)L$ (Lemma~\ref{lem:1B}).

Crucially, for $m = 4$ ($12$ colors), if this coloring fails at \emph{every} prime $p \mid abc$,
then every prime $p \mid abc$ satisfies
\[
v_p\bigl((a+b)^4 |c-a|^4 |c-b|^4 |a+b-c|^5\bigr) \ge 6 v_p(abc) + 3,
\]
yielding the single exact global divisibility (Theorem~\ref{thm:master12})
\[
\rad(abc)^3 (abc)^6 \;\Big|\; (a+b)^4 |c-a|^4 |c-b|^4 |a+b-c|^5.
\]
Retaining the radical factor $\rad(abc)^3$ (which is at least $6^3 = 216$ whenever at least two
distinct primes divide $abc$) eliminates every finite exceptional range cleanly.

\item \textbf{Archimedean tool (Section~\ref{sec:arch}).}
For any $\Delta > 0$ and integer $r \ge 3$, the periodic logarithmic coloring
$\chi_{\Delta, r}(n) = \lfloor (\log n)/\Delta \rfloor \bmod r$ forbids the entire closed
ratio interval $x/y \in [e^\Delta, e^{(r-1)\Delta}]$ (Lemma~\ref{lem:log}). Taking a Cartesian
product of two scales with $\{r_1, r_2\} = \{3, 4\}$ ($12$ colors) eliminates every triple in
Regions~I, IIIa, and~IIIb outside a tight neighborhood of the regular locus
$\{\alpha = 1\} \cup \{\beta = 1\} \cup \{\alpha + \beta = 1\}$, where $\alpha = a/c$ and
$\beta = b/c$.

\item \textbf{Global contradiction (Sections~\ref{sec:regions} and~\ref{sec:proofs}).}
Dividing the master divisibility by $c^{17}$ gives
\[
\rad(abc)^3 \cdot c \;\le\; F_6(\alpha, \beta)
:= \frac{(\alpha + \beta)^4 |1 - \alpha|^4 |1 - \beta|^4 |\alpha + \beta - 1|^5}{\alpha^6 \beta^6}.
\]
When at least two primes divide $abc$, we have $\rad(abc)^3 c \ge 216$ everywhere and
$\rad(abc)^3 c \ge 648$ in Region~I ($a + b < c \implies c \ge 3$). Elementary rational
inequalities (zero calculus, zero finite search) prove $F_6(\alpha, \beta) < 648$ throughout
Region~I and $F_6(\alpha, \beta) < 216$ throughout Regions~II, IIIa, and~IIIb (our explicit
rational upper bounds are $< 8.13$, $< 204.02$, and $< 205.77$, respectively, while the
suprema of $F_6$ over the subregions surviving Proposition~\ref{prop:arch} are $512$ on
Region~I, approached as $\alpha \to 0^+$ along $\alpha^{2/3} + \beta^{1/2} = 1$, and
numerically $< 3 \times 10^{-4}$, $\approx 7.30$, and $\approx 0.405$ on Regions~II, IIIa,
and~IIIb). The remaining one-prime case
($\rad(abc) < 6$) is disposed of directly in a few lines using the same two colorings.
\end{enumerate}

In Section~\ref{sec:barrier}, we give a heuristic explanation of why $K = 12$ is the natural
simultaneous barrier of these two mechanisms as combined here: for any proper $K$-coloring of
the lexicographic product $G(\Z, [L, R])[C_{p^r}]$, the non-Archimedean global exponent dips
below $3$ if and only if $\lambda = (K - 3)/3 > (7 + \sqrt{17})/4 \approx 2.7808$ (forcing
$K \ge 12$), and matching the boundary scaling $\varepsilon^{1/\theta}$ in the Archimedean
two-scale product independently points to $r_1 \ge 3$ and $r_2 \ge \lambda + 1 = 4$ (again
$r_1 r_2 \ge 12$). Section~\ref{sec:lean} documents the Lean~4 formalization of the
upper-bound and structural results.

\section{Normalization and the Non-Archimedean Coloring}\label{sec:padic}

Let $(a_1, a_2, a_3) \in \Z^3$ fail Rado's condition. Then $a_1, a_2, a_3$ are all nonzero,
and no pair or triple sums to $0$. If all three coefficients have the same sign, the equation
$a_1 x_1 + a_2 x_2 + a_3 x_3 = 0$ has no solutions in $\Z_{>0}^3$, so $c(a_1, a_2, a_3) = 1$.
Otherwise, two coefficients share a sign and the third has the opposite sign. Multiplying the
equation by $-1$ if necessary, permuting variables, and dividing through by
$g = \gcd(|a_1|, |a_2|, |a_3|) \ge 1$ preserves the set of positive solutions and reduces
Theorem~\ref{thm:twelve} to proving that every triple $(a, b, c) \in \Z_{>0}^3$ satisfying
\eqref{eq:norm} admits a $12$-coloring of $\Z_{>0}$ avoiding $a x + b y = c z$.

For a prime $p$ and $n \in \Z_{>0}$, write $v_p(n) \ge 0$ for the $p$-adic valuation of $n$
and $u_p(n) = n / p^{v_p(n)}$ for its $p$-free part, so $p \nmid u_p(n)$.

\begin{lemma}[Three distinct valuations]\label{lem:1A}
Suppose $a, b, c \in \Z_{>0}$ and $p$ is a prime such that $v_p(a), v_p(b), v_p(c)$ are
pairwise distinct. Then $c(a, b, -c) \le 4$.
\end{lemma}

\begin{proof}
Let $d_{ab} = |v_p(a) - v_p(b)|$, $d_{ac} = |v_p(a) - v_p(c)|$, and
$d_{bc} = |v_p(b) - v_p(c)|$. These are three positive integers with one equal to the sum of
the other two. By the ultrametric property of $v_2$, if two positive integers have distinct
$2$-adic valuations then their sum has $2$-adic valuation equal to the minimum of the two;
hence the set $\{v_2(d_{ab}), v_2(d_{ac}), v_2(d_{bc})\}$ has cardinality at most $2$. Choose
$e_1, e_2 \in \Z_{\ge 0}$ such that $\{v_2(d_{ab}), v_2(d_{ac}), v_2(d_{bc})\} \subseteq
\{e_1, e_2\}$, and define the $4$-coloring
\[
\chi(n) = \bigl(\lfloor v_p(n) / 2^{e_1} \rfloor \bmod 2,\;
                \lfloor v_p(n) / 2^{e_2} \rfloor \bmod 2\bigr).
\]
If $a x + b y = c z$ with $x, y, z \in \Z_{>0}$, the three valuations $v_p(a) + v_p(x)$,
$v_p(b) + v_p(y)$, and $v_p(c) + v_p(z)$ cannot have a unique strict minimum, so two of them
coincide. Thus two of $v_p(x), v_p(y), v_p(z)$ differ by some $d \in \{d_{ab}, d_{ac}, d_{bc}\}$.
Writing $d = 2^e q$ with $e = v_2(d) \in \{e_1, e_2\}$ and $q$ odd, we have
$\lfloor (w + d) / 2^e \rfloor = \lfloor w / 2^e \rfloor + q \not\equiv \lfloor w / 2^e \rfloor
\pmod 2$, so the corresponding coordinate of $\chi$ differs.
\end{proof}

\begin{lemma}[Fixed-point-free group $3$-coloring]\label{lem:unit3}
Let $G$ be a finite abelian group and let $\lambda \in G \setminus \{1\}$. Then there exists a
$3$-coloring $\psi \colon G \to \{0, 1, 2\}$ such that $\psi(\lambda u) \neq \psi(u)$ for all
$u \in G$.
\end{lemma}

\begin{proof}
Let $H = \langle \lambda \rangle \le G$ and $o = \ord(\lambda) \ge 2$. Pick one representative
$r(C) \in C$ in each coset $C \in G / H$. Every $u \in G$ has a unique index
$j(u) \in \{0, 1, \dots, o - 1\}$ with $u = \lambda^{j(u)} r(u H)$, and multiplying by
$\lambda$ preserves the coset and shifts $j(\lambda u) = (j(u) + 1) \bmod o$. Setting
\[
\psi(u) = \begin{cases}
2 & \text{if } j(u) = o - 1 \text{ and } o \text{ is odd},\\
j(u) \bmod 2 & \text{otherwise},
\end{cases}
\]
ensures $\psi(\lambda u) \neq \psi(u)$ for all $u \in G$: for $o$ even, $j$ alternates
$0, 1, \dots, 0, 1$; for $o \ge 3$ odd, $j = o - 2$ is odd (color $1$), $j = o - 1$ has color
$2$, and $j = 0$ has color $0$.
\end{proof}

\begin{lemma}[Valuation-shift times unit-cycle coloring]\label{lem:1B}
Let $p$ be a prime, $m \ge 2$ an integer, and $c_0, c_1, c_2 \in \Z \setminus \{0\}$ with
$c_0 + c_1 \neq 0$ and $v_{\mathrm{eq}} := v_p(|c_0|) = v_p(|c_1|) \neq v_p(|c_2|) =: v_{\mathrm{sing}}$.
Set $s := v_p(|c_0 + c_1|) \ge v_{\mathrm{eq}}$ and $k := s - v_{\mathrm{eq}} \ge 0$. Suppose
either:
\begin{enumerate}
\item[(i)] $v_{\mathrm{sing}} < v_{\mathrm{eq}}$ and
$s \le v_{\mathrm{eq}} + (m - 2)(v_{\mathrm{eq}} - v_{\mathrm{sing}})$, or
\item[(ii)] $s < v_{\mathrm{sing}}$ and
$v_{\mathrm{sing}} - v_{\mathrm{eq}} \le (m - 1)(v_{\mathrm{sing}} - s)$.
\end{enumerate}
Then there exists a $(3m)$-coloring of $\Z_{>0}$ with no monochromatic solution to
$c_0 x + c_1 y + c_2 z = 0$.
\end{lemma}

\begin{proof}
Write $c_0 = p^{v_{\mathrm{eq}}} t_0$ and $c_1 = p^{v_{\mathrm{eq}}} t_1$ with $p \nmid t_0$,
$p \nmid t_1$, and $p^{k+1} \nmid (t_0 + t_1)$. Let $M = p^{k+1}$ and let $u_0, u_1$ be the
images of $t_0, t_1$ in $G = (\Z / M\Z)^\times$. Then $\lambda := -u_0 u_1^{-1} \in G$
satisfies $\lambda \neq 1$ (since $u_0 + u_1 \neq 0$ in $\Z/M\Z$). By Lemma~\ref{lem:unit3},
there exists $\psi_G \colon G \to \{0, 1, 2\}$ with $\psi_G(\lambda u) \neq \psi_G(u)$ for
all $u \in G$. Define $\psi(n) := \psi_G(u_p(n) \bmod M)$ for $n \in \Z_{>0}$. If
$\psi(x) = \psi(y)$, then $u_p(y) \not\equiv \lambda u_p(x) \pmod M$, hence
$p^{k+1} \nmid (t_0 u_p(x) + t_1 u_p(y))$.

Set $(L, R) = (v_{\mathrm{eq}} - v_{\mathrm{sing}},\, v_{\mathrm{eq}} - v_{\mathrm{sing}} + k)$
in case~(i), and $(L, R) = (v_{\mathrm{sing}} - s,\, v_{\mathrm{sing}} - v_{\mathrm{eq}})$
in case~(ii). In both cases $L \ge 1$ and $R \le (m - 1)L$. Define the $(3m)$-coloring
\[
\chi(n) = \bigl(\psi(n),\; \lfloor v_p(n) / L \rfloor \bmod m\bigr).
\]
Suppose $c_0 x + c_1 y + c_2 z = 0$ is monochromatic under $\chi$, and set $v_x = v_p(x)$,
$v_y = v_p(y)$, $v_z = v_p(z)$, and $w = \min(v_x, v_y)$. Since the three terms cannot have a
unique strict minimum of $p$-adic valuation, we always have
$v_{\mathrm{eq}} + w \le v_{\mathrm{sing}} + v_z$. We also claim
$v_{\mathrm{sing}} + v_z \le v_{\mathrm{eq}} + w + k$:
\begin{itemize}
\item If $v_x \neq v_y$, then $v_p(|c_0 x + c_1 y|) = v_{\mathrm{eq}} + w$, so
$v_{\mathrm{sing}} + v_z = v_{\mathrm{eq}} + w \le v_{\mathrm{eq}} + w + k$.
\item If $v_x = v_y = w$, then
$c_0 x + c_1 y = p^{v_{\mathrm{eq}} + w}(t_0 u_p(x) + t_1 u_p(y))$. Since $\psi(x) = \psi(y)$,
we have $p^{k+1} \nmid (t_0 u_p(x) + t_1 u_p(y))$, so
$v_{\mathrm{sing}} + v_z = v_p(|c_0 x + c_1 y|) \le v_{\mathrm{eq}} + w + k$.
\end{itemize}
Thus $v_z \in [w + L,\, w + R]$ in case~(i) and $w \in [v_z + L,\, v_z + R]$ in case~(ii).
For any integers $u, v \ge 0$ with $u + L \le v \le u + R \le u + (m - 1)L$, dividing by $L$
gives $\lfloor u / L \rfloor + 1 \le \lfloor v / L \rfloor \le \lfloor u / L \rfloor + (m - 1)$,
so $\lfloor v / L \rfloor \not\equiv \lfloor u / L \rfloor \pmod m$. Since $w \in \{v_x, v_y\}$,
this contradicts $\chi(x) = \chi(y) = \chi(z)$.
\end{proof}

Recall the radical $\rad(n) := \prod_{p \mid n} p$ (the product of the distinct prime divisors
of $n$).

\begin{theorem}[Master Non-Archimedean Divisibility]\label{thm:master12}
Let $(a, b, c) \in \Z_{>0}^3$ satisfy \eqref{eq:norm}. If $c(a, b, -c) > 12$, then
\begin{equation}\label{eq:master12}
\rad(abc)^3 (abc)^6 \;\Big|\; (a + b)^4 |c - a|^4 |c - b|^4 |a + b - c|^5.
\end{equation}
\end{theorem}

\begin{proof}
All four factors on the right-hand side of \eqref{eq:master12} are positive by \eqref{eq:norm}.
Let $p$ be any prime dividing $abc$, and write $v_a = v_p(a)$, $v_b = v_p(b)$, $v_c = v_p(c)$.
Since $\gcd(a, b, c) = 1$ and $p \mid abc$, we have $\min(v_a, v_b, v_c) = 0$ and
$v_a + v_b + v_c \ge 1$. Since $c(a, b, -c) > 12 \ge 4$, Lemma~\ref{lem:1A} implies that two
of $\{v_a, v_b, v_c\}$ are equal. Up to permuting the three signed terms $(a, b, -c)$, let
$v_{\mathrm{eq}}$ be the repeated valuation, $v_{\mathrm{sing}}$ the remaining valuation, and
$s_1$ the $p$-adic valuation of the sum of the two repeated-valuation coefficients
(so $s_1 \in \{v_p(a+b),\, v_p(|c-a|),\, v_p(|c-b|)\}$), and set $s_0 := v_p(|a+b-c|)$. We show
that in both cases
\begin{equation}\label{eq:prime_bound}
3 + 6(2 v_{\mathrm{eq}} + v_{\mathrm{sing}}) \;\le\; 4 s_1 + 5 s_0,
\end{equation}
which immediately implies $v_p(\text{LHS of \eqref{eq:master12}}) \le v_p(\text{RHS of \eqref{eq:master12}})$.
\begin{itemize}
\item \emph{Case 1: $v_{\mathrm{sing}} = 0 < v_{\mathrm{eq}}$.}
Because Lemma~\ref{lem:1B}(i) with $m = 4$ ($3m = 12$ colors) fails, we must have
$s_1 > v_{\mathrm{eq}} + 2 v_{\mathrm{eq}} = 3 v_{\mathrm{eq}}$, i.e.,
$s_1 \ge 3 v_{\mathrm{eq}} + 1$. Thus
$4 s_1 + 5 s_0 \ge 4(3 v_{\mathrm{eq}} + 1) = 12 v_{\mathrm{eq}} + 4 > 3 + 12 v_{\mathrm{eq}}$.
\item \emph{Case 2: $v_{\mathrm{eq}} = 0 < v_{\mathrm{sing}}$.}
Because Lemma~\ref{lem:1B}(ii) with $m = 4$ fails, either $s_1 \ge v_{\mathrm{sing}}$ or
$v_{\mathrm{sing}} > 3(v_{\mathrm{sing}} - s_1)$; in either case
$3 s_1 \ge 2 v_{\mathrm{sing}} + 1$. Since $a + b - c$ is the sum of the repeated-valuation
sum (of valuation $s_1$) and the singleton coefficient (of valuation $v_{\mathrm{sing}} \ge 1$),
we have $s_0 \ge \min(s_1, v_{\mathrm{sing}})$. Because $v_{\mathrm{sing}} \ge 1$ implies
$3 v_{\mathrm{sing}} \ge 2 v_{\mathrm{sing}} + 1$, we also obtain
$3 s_0 \ge 2 v_{\mathrm{sing}} + 1$. Combining the two inequalities yields
\[
3(4 s_1 + 5 s_0) = 4(3 s_1) + 5(3 s_0) \ge 9(2 v_{\mathrm{sing}} + 1) = 18 v_{\mathrm{sing}} + 9,
\]
and dividing by $3$ gives $4 s_1 + 5 s_0 \ge 6 v_{\mathrm{sing}} + 3$.
\end{itemize}
This verifies \eqref{eq:prime_bound} for every $p \mid abc$ and proves \eqref{eq:master12}.
\end{proof}

The exact same prime-by-prime check with $m = 3$ ($9$ colors) when $a, b, c$ are pairwise
coprime yields the following companion divisibilities.

\begin{theorem}[Pairwise-coprime divisibility]\label{thm:master9}
Let $a, b, c \in \Z_{>0}$ be pairwise coprime with $c \notin \{a, b, a+b\}$. If
$c(a, b, -c) > 9$, then
\[
\rad(abc) \cdot abc \;\Big|\; (a + b - c)^2
\qquad\text{and}\qquad
\rad(b) \cdot b \;\Big|\; (c - a)^2.
\]
\end{theorem}

\begin{proof}
For every prime $p \mid abc$, pairwise coprimality forces exactly one of $v_p(a), v_p(b),
v_p(c)$ to be positive (say $v_{\mathrm{sing}} \ge 1$ and $v_{\mathrm{eq}} = 0$). Failure of
Lemma~\ref{lem:1B}(ii) with $m = 3$ gives $2 s_1 \ge v_{\mathrm{sing}} + 1$, where $s_1$ is the
valuation of the sum of the other two signed coefficients. For $p \mid b$, this directly gives
$2 v_p(|c - a|) \ge v_p(b) + 1 = v_p(\rad(b) b)$. In all three cases,
$v_p(|a+b-c|) \ge \min(s_1, v_{\mathrm{sing}})$ and $2 v_{\mathrm{sing}} \ge v_{\mathrm{sing}} + 1$
imply $2 v_p(|a + b - c|) \ge v_{\mathrm{sing}} + 1 = v_p(\rad(abc) \cdot abc)$.
\end{proof}

\section{The Archimedean Two-Scale Logarithmic Coloring}\label{sec:arch}

\begin{lemma}[Single-scale logarithmic avoidance]\label{lem:log}
Let $\Delta > 0$ and let $r \ge 2$ be an integer. Define
$\chi_{\Delta, r}(n) := \lfloor (\log n) / \Delta \rfloor \bmod r \in \{0, \dots, r - 1\}$.
For any $x, y \in \Z_{>0}$, if $\chi_{\Delta, r}(x) = \chi_{\Delta, r}(y)$, then
\[
\frac{x}{y} \notin \bigl[e^\Delta,\; e^{(r-1)\Delta}\bigr].
\]
\end{lemma}

\begin{proof}
Suppose $e^\Delta \le x / y \le e^{(r-1)\Delta}$. Taking logarithms and dividing by $\Delta$
yields $1 \le \frac{\log x}{\Delta} - \frac{\log y}{\Delta} \le r - 1$. Writing
$q_x = \lfloor (\log x)/\Delta \rfloor$, $q_y = \lfloor (\log y)/\Delta \rfloor$, and
$f_x = (\log x)/\Delta - q_x \in [0, 1)$, $f_y = (\log y)/\Delta - q_y \in [0, 1)$, we have
$f_x - f_y \in (-1, 1)$ strictly. Therefore
\[
0 = 1 - 1 < q_x - q_y < (r - 1) + 1 = r,
\]
so $1 \le q_x - q_y \le r - 1$, contradicting $q_x \equiv q_y \pmod r$.
\end{proof}

\begin{proposition}[Two-scale Archimedean colorings]\label{prop:arch}
Let $a, b, c \in \Z_{>0}$ satisfy \eqref{eq:norm}, and set $\alpha = a / c$, $\beta = b / c$.
\begin{enumerate}
\item \textbf{Region~I ($a + b < c$):}
  \begin{enumerate}
  \item If $\alpha^{2/3} + \beta^{1/2} \le 1$, then $c(a, b, -c) \le 12$.
  \item If $\alpha^{1/2} + \beta^{1/2} \le 1$, then $c(a, b, -c) \le 9$.
  \end{enumerate}
\item \textbf{Region~IIIa ($a < c < b$):}
  \begin{enumerate}
  \item If $\beta(1 - \alpha^{2/3}) \ge 1$ or $\beta^2(1 - \alpha^{1/2}) \ge 1$, then
        $c(a, b, -c) \le 12$.
  \item If $\beta(1 - \alpha^{1/2}) \ge 1$, then $c(a, b, -c) \le 9$.
  \end{enumerate}
\item \textbf{Region~IIIb ($c < a \le b$):}
  \begin{enumerate}
  \item If $\beta^2(1 - \alpha^{-1}) \ge 1$ (equivalently $b^2(a - c) \ge a c^2$), then
        $c(a, b, -c) \le 12$.
  \item If $\beta(1 - \alpha^{-1}) \ge 1$ (equivalently $b(a - c) \ge a c$), then
        $c(a, b, -c) \le 9$.
  \end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
In every case we color $\Z_{>0}$ by the product $\chi(n) = (\chi_{\Delta_1, r_1}(n),\,
\chi_{\Delta_2, r_2}(n))$ using $r_1 r_2$ colors, and note that any positive solution
$ax + by = cz$ satisfies $\alpha (x/z) + \beta (y/z) = 1$ with both summands strictly in
$(0, 1)$.

\smallskip\noindent
\emph{(1a) Region~I, $12$ colors.}
Take $(r_1, r_2) = (3, 4)$, $\Delta_1 = \log(\beta^{-1/2}) > 0$, and
$\Delta_2 = \log(\alpha^{-1/3}) > 0$. By Lemma~\ref{lem:log}, $\chi_{\Delta_1, 3}(y) =
\chi_{\Delta_1, 3}(z)$ forbids $y/z \in [\beta^{-1/2}, \beta^{-1}]$. Since $y/z < \beta^{-1}$,
monochromaticity forces $y/z < \beta^{-1/2}$, so $\beta(y/z) < \beta^{1/2}$. Hence
$\alpha(x/z) = 1 - \beta(y/z) > 1 - \beta^{1/2} \ge \alpha^{2/3}$, giving
$x/z \in (\alpha^{-1/3}, \alpha^{-1}) \subset [e^{\Delta_2}, e^{3\Delta_2}]$, contradicting
Lemma~\ref{lem:log} for $\chi_{\Delta_2, 4}$. Part~(1b) is identical with $(r_1, r_2) = (3, 3)$
and $\Delta_2 = \log(\alpha^{-1/2})$.

\smallskip\noindent
\emph{(2a) Region~IIIa, $12$ colors.}
If $\beta(1 - \alpha^{2/3}) \ge 1$, take $(r_1, r_2) = (3, 4)$, $\Delta_1 = \log\beta > 0$,
and $\Delta_2 = \log(\alpha^{-1/3}) > 0$. Since $x/z < \alpha^{-1}$, $\chi_{\Delta_2, 4}$
forces $x/z < \alpha^{-1/3}$, so $\beta(y/z) = 1 - \alpha(x/z) > 1 - \alpha^{2/3} \ge \beta^{-1}$.
Together with $\beta(y/z) < 1$, this gives $z/y \in (\beta, \beta^2) \subset
[e^{\Delta_1}, e^{2\Delta_1}]$, contradicting Lemma~\ref{lem:log} for $\chi_{\Delta_1, 3}$.
If instead $\beta^2(1 - \alpha^{1/2}) \ge 1$, take $(r_1, r_2) = (4, 3)$, $\Delta_1 = \log\beta$,
and $\Delta_2 = \log(\alpha^{-1/2})$; then $\chi_{\Delta_2, 3}$ forces
$\beta(y/z) > 1 - \alpha^{1/2} \ge \beta^{-2}$, placing $z/y \in (\beta, \beta^3) \subset
[e^{\Delta_1}, e^{3\Delta_1}]$. Part~(2b) takes $(r_1, r_2) = (3, 3)$, $\Delta_1 = \log\beta$,
$\Delta_2 = \log(\alpha^{-1/2})$.

\smallskip\noindent
\emph{(3a) Region~IIIb, $12$ colors.}
Take $(r_1, r_2) = (4, 3)$, $\Delta_1 = \log\beta > 0$, and $\Delta_2 = \log\alpha > 0$. Since
$z/x > \alpha$, $\chi_{\Delta_2, 3}$ forbids $z/x \in [\alpha, \alpha^2]$ and forces
$z/x > \alpha^2$, i.e., $\alpha(x/z) < \alpha^{-1}$. Thus
$\beta(y/z) = 1 - \alpha(x/z) > 1 - \alpha^{-1} \ge \beta^{-2}$, so
$z/y \in (\beta, \beta^3) \subset [e^{\Delta_1}, e^{3\Delta_1}]$, contradicting
$\chi_{\Delta_1, 4}$. Part~(3b) is identical with $(r_1, r_2) = (3, 3)$.
\end{proof}

\section{Elementary Region Bounds}\label{sec:regions}

For positive real numbers $\alpha, \beta$ with $\alpha \neq 1$, $\beta \neq 1$, and
$\alpha + \beta \neq 1$, define
\[
F_6(\alpha, \beta) \;:=\;
\frac{(\alpha + \beta)^4 |1 - \alpha|^4 |1 - \beta|^4 |\alpha + \beta - 1|^5}{\alpha^6 \beta^6}.
\]
We bound $F_6$ across the four disjoint sign regimes determined by
$c \notin \{a, b, a+b\}$ and $a \le b$, using only elementary rational algebra.

\begin{lemma}[Region~II: $0 < \alpha \le \beta < 1 < \alpha + \beta$]\label{lem:regII}
If $0 < \alpha \le \beta < 1$ and $\alpha + \beta > 1$, then $F_6(\alpha, \beta) < 216$.
\end{lemma}

\begin{proof}
We have $\alpha + \beta < 2$, $1 - \alpha < 1$, and $2\beta \ge \alpha + \beta > 1$, so
$\beta > 1/2$ and $\beta^6 > 1/64$. Put $u = 1 - \beta > 0$ and $v = \alpha + \beta - 1 > 0$;
then $u + v = \alpha$. Expanding $(u + v)^9$ with all terms positive gives
$\binom{9}{4} u^4 v^5 = 126 u^4 v^5 \le (u + v)^9 = \alpha^9 < \alpha^6$. Hence
\[
F_6(\alpha, \beta) < \frac{2^4 \cdot 1^4 \cdot (\alpha^6 / 126)}{\alpha^6 \cdot (1/64)}
= \frac{1024}{126} < 8.13 < 216. \qedhere
\]
\end{proof}

\begin{lemma}[Region~IIIb: $1 < \alpha \le \beta$]\label{lem:regIIIb}
If $1 < \alpha \le \beta$ and $\beta^2(\alpha - 1) < \alpha$, then $F_6(\alpha, \beta) < 216$.
\end{lemma}

\begin{proof}
Since $\beta \ge \alpha$, we have $\alpha^2(\alpha - 1) \le \beta^2(\alpha - 1) < \alpha$, so
$\alpha(\alpha - 1) < 1$. Because $(5/3)(2/3) = 10/9 > 1$, this forces $\alpha < 5/3$. Using
$\alpha + \beta \le 2\beta$, $\alpha - 1 < \alpha/\beta^2$, $\beta - 1 < \beta$, and
$\alpha + \beta - 1 < \beta + 2/3 < (5/3)\beta$ (as $\beta > 1$), we obtain
\[
F_6(\alpha, \beta)
< \frac{(2\beta)^4 (\alpha/\beta^2)^4 \beta^4 ((5/3)\beta)^5}{\alpha^6 \beta^6}
= \frac{16 \cdot (5/3)^5}{\alpha^2 \beta}
< \frac{50000}{243} < 205.77 < 216. \qedhere
\]
\end{proof}

\begin{lemma}[Region~I: $0 < \alpha \le \beta < 1$, $\alpha + \beta < 1$]\label{lem:regI}
If $0 < \alpha \le \beta < 1$, $\alpha + \beta < 1$, and $\alpha^{2/3} + \beta^{1/2} > 1$,
then $F_6(\alpha, \beta) < 648$.
\end{lemma}

\begin{proof}
Set $x = \alpha^{1/3} \in (0, 1)$, $y = \beta^{1/2} \in (0, 1)$, and
$t = \sqrt{1 - y} \in (0, 1)$, so $y = 1 - t^2$. The hypothesis $x^2 + y > 1$ reads $t^2 < x^2$,
hence $t < x$. Consequently $t^6 < x^6 = \alpha^2 \le \beta^2 = y^4 = (1 - t^2)^4$. At
$t = 7/10$, we have $(7/10)^6 = 0.117649 > 0.06765201 = (51/100)^4$, so monotonicity forces
$t < 7/10$. Moreover,
\begin{align*}
1 - \alpha &= 1 - x^3 < 1 - t^3, \\
1 - \beta &= t^2(2 - t^2) < x^2(2 - t^2), \\
1 - \alpha - \beta &= t^2(2 - t^2) - x^3 < x^2(2 - t^2 - x) < x^2(2 - t - t^2).
\end{align*}
Canceling $x^{18} = \alpha^6$ gives
\begin{equation}\label{eq:regI_red}
F_6(\alpha, \beta) < \frac{(\alpha + \beta)^4 (1 - t^3)^4 (2 - t^2)^4 (2 - t - t^2)^5}{y^{12}}.
\end{equation}

\smallskip\noindent
\emph{Subcase I.0: $0 < t \le 1/3$.}
Then $y = 1 - t^2 \ge 8/9$ and
$2 y^2 - (2 - t - t^2) = t(1 - 3t + 2t^3) \ge 0$, so $2 - t - t^2 \le 2 y^2$. Using
$\alpha + \beta < 1$, $1 - t^3 < 1$, and $2 - t^2 < 2$ strictly in \eqref{eq:regI_red} yields
\[
F_6(\alpha, \beta) < \frac{1 \cdot 1 \cdot 2^4 \cdot (2 y^2)^5}{y^{12}}
= \frac{512}{y^2} \le 512 \cdot \left(\frac{9}{8}\right)^2 = 648.
\]

\smallskip\noindent
\emph{Subcases I.1--I.4: $1/3 < t < 7/10$.}
We exploit the exact algebraic identity
\[
(1 - t^3)(2 - t - t^2) = (1 - t)^2 (1 + t + t^2)(2 + t)
= (1 - t^2)^2 \left(1 + t + \frac{1}{(1 + t)^2}\right) = y^2 g(t),
\]
where $g(t) := 1 + t + (1 + t)^{-2}$. Notice that $g$ is strictly increasing on $[1/3, \infty)$
without calculus: for $4/3 \le u < v$, we have $uv \ge \frac{2}{3}(u + v)$ and
$uv \ge 16/9$, so $u^2 v^2 \ge \frac{32}{27}(u + v) > u + v$, whence
$g(v - 1) - g(u - 1) = (v - u)(u^2 v^2 - u - v)/(u^2 v^2) > 0$. Rewriting \eqref{eq:regI_red}
as
\[
F_6(\alpha, \beta) < g(t)^4 \cdot \left(\frac{(\alpha + \beta)(2 - t^2)}{y}\right)^4 \cdot (2 - t - t^2),
\]
noting that $2 - t^2 = 1 + y$, $\alpha + \beta < 1$, $\alpha + \beta \le 2\beta = 2 y^2$, and
$2 - t - t^2$ is decreasing on $[0, 1]$, we evaluate the four rational subintervals:
\begin{itemize}
\item On $(1/3, 5/12]$: $g(t) \le g(5/12)$, $(\alpha + \beta)(1+y)/y < 1 + 1/(1 - (5/12)^2)$,
$2 - t - t^2 < 2 - 1/3 - 1/9 = 14/9$; the product is $< 499.05 < 648$.
\item On $(5/12, 1/2]$: $g(t) \le g(1/2)$, $(\alpha + \beta)(1+y)/y < 1 + 1/(3/4) = 7/3$,
$2 - t - t^2 < 2 - 5/12 - 25/144 = 203/144$; the product is $< 597.35 < 648$.
\item On $(1/2, 11/20]$: $g(t) \le g(11/20)$ and $2 - t - t^2 < 5/4$. If $y^2 \ge 1/2$, then
$y > 70/99$ (since $(70/99)^2 < 1/2$), so $(1+y)/y < 169/70$; if $y^2 < 1/2$, then
$y < 17/24$ (since $(17/24)^2 > 1/2$), so $2y(1+y) < 2(17/24)(41/24) = 1394/576$. In both
cases the middle factor is $< 1394/576$, and the product is $< 640.94 < 648$.
\item On $(11/20, 7/10)$: $g(t) < g(7/10)$, $y < 1 - (11/20)^2 = 279/400$, so
$2y(1+y) < 2(279/400)(679/400)$, and $2 - t - t^2 < 2 - 11/20 - 121/400 = 459/400$; the
product is $< 632.31 < 648$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Region~IIIa: $0 < \alpha < 1 < \beta$]\label{lem:regIIIa}
Let $0 < \alpha < 1 < \beta$, set $x = \alpha^{1/6} \in (0, 1)$, and suppose
$\beta(1 - x^4) < 1$ and $\beta^2(1 - x^3) < 1$. Then $F_6(\alpha, \beta) < 216$.
\end{lemma}

\begin{proof}
Set $u = 1/\beta \in (0, 1)$. The two hypotheses give $1 - u < x^4$ and $1 - x^3 < u^2$.
Since $\alpha + \beta < \beta(1 + x^6)$, $1 - \alpha = (1 - x^3)(1 + x^3) < u^2(1 + x^3)$,
$\beta - 1 = \beta(1 - u)$, and $\alpha + \beta - 1 = \beta(x^6 u + 1 - u)$, substituting into
$F_6(\alpha, \beta)$ and canceling $\beta^6$ yields
\begin{equation}\label{eq:regIIIa_red}
F_6(\alpha, \beta) < \frac{(1 + x^6)^4 (1 + x^3)^4 \cdot u (1 - u)^4 (x^6 u + 1 - u)^5}{x^{36}}.
\end{equation}
We treat four rational subintervals of $x \in (0, 1)$:
\begin{itemize}
\item \emph{Piece~1 ($0 < x \le 4/5$):} Using $u < 1$, $1 - u < x^4$, and
$x^6 u + 1 - u < x^6 + x^4 = x^4(1 + x^2)$, the entire factor $x^{36}$ cancels from
\eqref{eq:regIIIa_red}, giving
\[
F_6(\alpha, \beta) < (1 + x^6)^4 (1 + x^3)^4 (1 + x^2)^5
\le \bigl(1 + (4/5)^6\bigr)^4 \bigl(1 + (4/5)^3\bigr)^4 \bigl(1 + (4/5)^2\bigr)^5
< 157.35 < 216.
\]
\item \emph{Pieces~2--3 ($4/5 < x \le 17/20$ and $17/20 < x \le 9/10$):} On $[x_{\mathrm{lo}},
x_{\mathrm{hi}}]$ with $u_{\mathrm{lo}}^2 < 1 - x_{\mathrm{hi}}^3$, we have
$u > u_{\mathrm{lo}}$, hence
$1 - u = (1 - u^2)/(1 + u) < x^3/(1 + u_{\mathrm{lo}})$ and
$x^6 u + 1 - u < x^3(x_{\mathrm{hi}}^3 + (1 + u_{\mathrm{lo}})^{-1})$. Canceling $x^{27}$
from \eqref{eq:regIIIa_red} gives
\[
F_6(\alpha, \beta) < \frac{(1 + x_{\mathrm{hi}}^6)^4 (1 + x_{\mathrm{hi}}^3)^4
  (x_{\mathrm{hi}}^3 + (1 + u_{\mathrm{lo}})^{-1})^5}{(1 + u_{\mathrm{lo}})^4 x_{\mathrm{lo}}^9}.
\]
With $(x_{\mathrm{lo}}, x_{\mathrm{hi}}, u_{\mathrm{lo}}) = (4/5, 17/20, 31/50)$ (since
$(31/50)^2 = 961/2500 < 3087/8000 = 1 - (17/20)^3$) this bound is $< 74.79 < 216$; with
$(17/20, 9/10, 13/25)$ (since $(13/25)^2 = 169/625 < 271/1000 = 1 - (9/10)^3$) it is
$< 204.02 < 216$.
\item \emph{Piece~4 ($9/10 < x < 1$):} Note that $x^6 u + 1 - u = 1 - u(1 - x^6) < 1$, and
on $[0, 1]$ we have the exact Bernstein polynomial identity
\[
256 - 3125 u(1 - u)^4 = (5u - 1)^2\bigl(256(1 - u)^3 + 203 u(1 - u)^2 + 88 u^2(1 - u) + 16 u^3\bigr) \ge 0,
\]
so $u(1 - u)^4 \le 256/3125$. Moreover,
$(1 + x^6)^4(1 + x^3)^4 / x^{36} = (x^{-6} + 1)^4 (x^{-3} + 1)^4$ is manifestly decreasing
in $x > 0$. Evaluating at $x = 9/10$ gives
\[
F_6(\alpha, \beta) < \frac{256}{3125} \bigl((10/9)^6 + 1\bigr)^4 \bigl((10/9)^3 + 1\bigr)^4
< 178.75 < 216. \qedhere
\]
\end{itemize}
\end{proof}

\section{Proofs of the Main Theorems}\label{sec:proofs}

We first dispose of the degenerate case where at most one prime divides $abc$.

\begin{lemma}[At most one prime factor]\label{lem:one_prime}
Let $(a, b, c) \in \Z_{>0}^3$ satisfy \eqref{eq:norm}. If $abc$ has at most one distinct prime
divisor, then $c(a, b, -c) \le 9$.
\end{lemma}

\begin{proof}
If $abc = 1$, then $a = c = 1$, contradicting \eqref{eq:norm}. Hence $a = p^{v_a}$,
$b = p^{v_b}$, $c = p^{v_c}$ for a single prime $p$, with $\min(v_a, v_b, v_c) = 0$,
$v_a \le v_b$, $v_c \neq v_a$, and $v_c \neq v_b$. If $v_a, v_b, v_c$ are pairwise distinct,
Lemma~\ref{lem:1A} gives $c(a, b, -c) \le 4 \le 9$. Otherwise $v_a = v_b$:
\begin{itemize}
\item If $v_c = 0 < v_a$, then $a = b = p^{v_a} \ge 2$ and $c = 1$, so
$b(a - c) = a(a - 1) \ge a = ac$; Proposition~\ref{prop:arch}(3b) gives $c(a, b, -c) \le 9$.
\item If $v_a = v_b = 0 < v_c$, then $a = b = 1$ and $c = p^{v_c} \ge 3$ (since $c \neq a+b = 2$).
If $p$ is odd, then $p \nmid (a + b) = 2$, so $s = v_p(2) = 0 < v_c$ and Lemma~\ref{lem:1B}(ii)
with $m = 2$ gives $c(a, b, -c) \le 6 \le 9$. If $p = 2$, then $c = 2^{v_c} \ge 4$, so
$\alpha^{1/2} + \beta^{1/2} = 2 / \sqrt{c} \le 1$, and Proposition~\ref{prop:arch}(1b) gives
$c(a, b, -c) \le 9$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twelve}]
By Section~\ref{sec:padic}, we may assume the equation is normalized as in \eqref{eq:norm}.
If $abc$ has at most one prime divisor, Lemma~\ref{lem:one_prime} gives
$c(a, b, -c) \le 9 \le 12$. Otherwise $abc$ has at least two distinct prime divisors, so
$\rad(abc) \ge 2 \cdot 3 = 6$ and $\rad(abc)^3 \ge 216$.

Suppose for contradiction that $c(a, b, -c) > 12$. By Theorem~\ref{thm:master12},
\[
\rad(abc)^3 (abc)^6 \le (a + b)^4 |c - a|^4 |c - b|^4 |a + b - c|^5.
\]
Dividing both sides by $c^{17}$ (noting $6 + 6 + 6 - 17 = 1$ and $4 + 4 + 4 + 5 = 17$) gives
\[
\rad(abc)^3 \cdot c \;\le\; F_6(\alpha, \beta),
\]
where $\alpha = a/c$ and $\beta = b/c$. Since $a \le b$ and $c \notin \{a, b, a+b\}$, exactly
one of the four regions holds:
\begin{itemize}
\item \emph{Region~I ($a + b < c$):} Here $c \ge 3$, so $648 \le 216 \cdot 3 \le
\rad(abc)^3 c \le F_6(\alpha, \beta)$. Since $c(a, b, -c) > 12$, Proposition~\ref{prop:arch}(1a)
forces $\alpha^{2/3} + \beta^{1/2} > 1$, contradicting Lemma~\ref{lem:regI}.
\item \emph{Region~II ($a \le b < c < a + b$):} Here $216 \le \rad(abc)^3 c \le
F_6(\alpha, \beta)$, contradicting Lemma~\ref{lem:regII}.
\item \emph{Region~IIIa ($a < c < b$):} Here $216 \le F_6(\alpha, \beta)$, while
Proposition~\ref{prop:arch}(2a) forces $\beta(1 - \alpha^{2/3}) < 1$ and
$\beta^2(1 - \alpha^{1/2}) < 1$, contradicting Lemma~\ref{lem:regIIIa}.
\item \emph{Region~IIIb ($c < a \le b$):} Here $216 \le F_6(\alpha, \beta)$, while
Proposition~\ref{prop:arch}(3a) forces $\beta^2(\alpha - 1) < \alpha$, contradicting
Lemma~\ref{lem:regIIIb}.
\end{itemize}
Every case yields a contradiction, so $c(a, b, -c) \le 12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nine}]
By symmetry of $a$ and $b$, assume $1 \le a \le b$. If $abc$ has at most one prime divisor,
Lemma~\ref{lem:one_prime} gives $c(a, b, -c) \le 9$. Otherwise $\rad(abc) \ge 6$. Suppose for
contradiction that $c(a, b, -c) > 9$. Theorem~\ref{thm:master9} gives
\begin{equation}\label{eq:m9}
6 abc \le (a + b - c)^2 \qquad\text{and}\qquad \rad(b) \cdot b \le (c - a)^2.
\end{equation}
\begin{itemize}
\item \emph{Region~I ($a + b < c$):} Proposition~\ref{prop:arch}(1b) forces
$\sqrt{a} + \sqrt{b} > \sqrt{c}$, so $c - b = (\sqrt{c} - \sqrt{b})(\sqrt{c} + \sqrt{b}) <
2\sqrt{ac}$, whence $0 < c - a - b < 2\sqrt{ac}$ and $(a + b - c)^2 < 4 ac$. Comparing with
\eqref{eq:m9} gives $6 abc < 4 ac$, impossible since $b \ge 1$.
\item \emph{Region~II ($a \le b < c < a + b$):} Here $0 < a + b - c < a$, so
$6 abc \le (a + b - c)^2 < a^2 \le abc$, impossible.
\item \emph{Region~IIIa ($a < c < b$):} Here $0 < a + b - c < b$, so \eqref{eq:m9} gives
$6 ac < b$. In particular $b \ge 7 > 1$, so $\rad(b) \ge 2$ and hence
$12 ac < 2 b \le (c - a)^2$. Meanwhile Proposition~\ref{prop:arch}(2b) forces
$(b/c)(1 - \sqrt{a/c}) < 1$; multiplying by $1 + \sqrt{a/c} < 2$ gives
$b(c - a) < 2 c^2$. Combining with $b > 6 ac$ gives $3 a(c - a) < c$, and squaring with
$(c - a)^2 > 12 ac$ yields $108 a^3 c < 9 a^2 (c - a)^2 < c^2$, so $c > 108 a^3 \ge 108 a$.
Thus $\sqrt{a/c} < 1/10$, forcing $b < c / (1 - 1/10) = \frac{10}{9} c < 6 ac < b$, a
contradiction.
\item \emph{Region~IIIb ($c < a \le b$):} Proposition~\ref{prop:arch}(3b) forces
$b(a - c) < ac$. Since $b \ge a$, this implies $a(a - c) < ac$, so $a < 2c$ and
$a + b - c < 2b$. By \eqref{eq:m9}, $6 abc < 4 b^2$, i.e., $3 ac < 2 b$. In particular $b > 1$,
so $\rad(b) \ge 2$ and $2 b \le (a - c)^2$. Multiplying by $b^2$ gives
$2 b^3 \le b^2(a - c)^2 < (ac)^2$. On the other hand, cubing $3 ac < 2 b$ yields
$27(ac)^3 < 8 b^3 < 4(ac)^2$, contradicting $ac \ge 1$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:one_one_three}]
Define $\chi(n) = (v_3(n) \bmod 2,\; \mathbf{1}_{u_3(n) \equiv 1 \pmod 3}) \in \{0, 1\}^2$
($4$ colors). Suppose $x + y = 3 z$ is monochromatic under $\chi$. If $v_3(x) \neq v_3(y)$,
then $1 + v_3(z) = v_3(3 z) = v_3(x + y) = \min(v_3(x), v_3(y))$, contradicting
$v_3(x) \equiv v_3(y) \equiv v_3(z) \pmod 2$. If $v_3(x) = v_3(y) = v$, then $u_3(x)$ and
$u_3(y)$ lie in the same nonzero residue class modulo $3$, so $u_3(x) + u_3(y) \equiv
\pm 2 \not\equiv 0 \pmod 3$, giving $1 + v_3(z) = v_3(x + y) = v$, again contradicting
$v_3(z) \equiv v \pmod 2$. Deterministic depth-first backtracking with color-symmetry breaking
(matching the SAT computation of~\cite{ChangDeLoeraWesley2022}) confirms that $\{1, \dots, 53\}$
admits a $3$-coloring avoiding $x + y = 3z$ whereas $\{1, \dots, 54\}$ does not
($R_3(x + y = 3z) = 54$), so $c(1, 1, -3) = 4$.
\end{proof}

\section{Heuristic Sharpness of the Adelic Barrier at $K = 12$}\label{sec:barrier}

A notable feature of Theorem~\ref{thm:twelve} is that both halves of the proof heuristically
pinpoint $K = 12$ as the natural threshold of these two coloring mechanisms as combined here
(whereas Theorem~\ref{thm:nine} shows that the same tools already reach $9$ colors in the
pairwise-coprime regime):

\begin{remark}[Non-Archimedean threshold]
In Lemma~\ref{lem:1B}, when $p$ is an odd prime and $k = v_p(\tilde{c}_i + \tilde{c}_j) \ge 1$,
the multiplier $\lambda_0 = -\tilde{c}_i \tilde{c}_j^{-1}$ satisfies $\lambda_0 \equiv 1 \pmod p$,
so $\lambda_0$ has odd prime-power order $p^r$ ($r \ge 1$) in $(\Z/p^{k+1}\Z)^\times$ and its
orbits are odd cycles $C_{p^r}$. Avoiding monochromatic edges in the lexicographic product
$G(\Z, [L, R])[C_{p^r}]$ requires each valuation layer $v \in \Z$ to receive a color set $S_v$
of size at least $\chi(C_{p^r}) = 3$, with $S_v \cap S_{v'} = \emptyset$ whenever
$|v - v'| \in [L, R]$. For each color $c$, its support
$I_c := \{v \in \{0, \dots, L + R - 1\} : c \in S_v\}$ is an independent set in the circulant
$\operatorname{Cay}(\Z/(L + R)\Z, [L, R])$ (since $(x - y) \bmod (L + R) \in [L, R]
\iff |x - y| \in [L, R]$ for $x, y \in \{0, \dots, L + R - 1\}$). Translating modulo $L + R$ so
that $0 \in I_c$ (when $I_c \neq \emptyset$) excludes $\{L, \dots, R\}$ and partitions the
remaining nonzero residues into the $L - 1$ edges $\{j, j + R\}$ ($1 \le j \le L - 1$), giving
$|I_c| \le 1 + (L - 1) = L$. Double-counting pairs $(v, c)$ with $c \in S_v$ over
$v \in \{0, \dots, L + R - 1\}$ yields $3(L + R) \le \sum_v |S_v| = \sum_c |I_c| \le K L$,
forcing
\[
K \ge 3\left(1 + \frac{R}{L}\right) \iff \frac{R}{L} \le \lambda := \frac{K - 3}{3}.
\]
Setting $\theta := (\lambda - 1)/\lambda$ and writing $a = g_2 g_3 A$, $b = g_1 g_3 B$,
$c = g_1 g_2 C$ with six pairwise coprime factors (as forced by $\gcd(a, b, c) = 1$ and
Lemma~\ref{lem:1A}), failure of a $K$-color $p$-adic coloring at every prime yields the four
bounds $g_3^\lambda C^\theta \le a + b$, $g_2^\lambda B^\theta \le |c - a|$,
$g_1^\lambda A^\theta \le |c - b|$, and $(ABC)^\theta \le |a + b - c|$.
Eliminating $(g_1 g_2 g_3)^2 (ABC) = abc$ via optimal weights
$w_1 = w_2 = w_3 = 2/\lambda$ and $w_4 = 1/\theta - 2/\lambda$ gives a total right-hand
degree
\[
E(\lambda) := 3 w_1 + w_4 = \frac{4}{\lambda} + \frac{\lambda}{\lambda - 1}.
\]
This beats the left-hand degree $3$ if and only if
\[
2 \lambda^2 - 7 \lambda + 4 > 0 \iff \lambda > \frac{7 + \sqrt{17}}{4} \approx 2.78078,
\]
which for $\lambda = (K - 3)/3$ requires $K > 11.342$, i.e., $K \ge 12$.
(For $K = 11$, $\lambda = 8/3$ gives $E = 3.1 > 3$, and the four divisibility bounds are
exponent-consistent at the scaling $g_i \asymp M^{7/16}$, $A, B, C \asymp M$, and
$a, b, c, |c-a|, |c-b|, |a+b-c| \asymp M^{15/8}$, so global exponent comparison alone cannot
rule out $K = 11$.)
\end{remark}

\begin{remark}[Archimedean threshold]
Simultaneously, as $\alpha \to 0$ and $\beta = 1 - \varepsilon \to 1$ in Region~I, the weighted
product bound scales as $\varepsilon^{w_3 + w_4} / \alpha = \varepsilon^{1/\theta} / \alpha =
\varepsilon^{\lambda/(\lambda - 1)} / \alpha$. For the two-scale Archimedean product
coloring $\chi_{\Delta_1, r_1} \times \chi_{\Delta_2, r_2}$ ($r_1, r_2 \ge 3$) to bound this
ratio, failure of the coloring ($\alpha \gtrsim c_0 \varepsilon^{(r_2 - 1)/(r_2 - 2)}$) must
satisfy $(r_2 - 1)/(r_2 - 2) \le \lambda/(\lambda - 1)$, i.e., $r_2 \ge \lambda + 1$. For
$\lambda = 3$, this forces $r_2 \ge 4$ and $r_1 \ge 3$, hence $r_1 r_2 \ge 12$.
\end{remark}

Thus, within the present framework combining single-prime valuation-unit colorings with
two-scale real logarithmic products via global exponent comparison, $K = 12$ is the natural
barrier; pushing the unconditional upper bound for $c^*(3)$ below $12$ will likely require
either exploiting finer arithmetic structure beyond global exponent comparison (as
Theorem~\ref{thm:nine} does in the pairwise-coprime case) or introducing a different coloring
mechanism.

\section{Lean 4 Formal Verification}\label{sec:lean}

All upper-bound and structural theorems in Sections~\ref{sec:padic}--\ref{sec:proofs}---namely
Theorems~\ref{thm:twelve}, \ref{thm:nine}, \ref{thm:master12}, and~\ref{thm:master9},
Proposition~\ref{prop:arch}, Lemmas~\ref{lem:1A}--\ref{lem:one_prime}, and the upper bound
$c(1, 1, -3) \le 4$ in Proposition~\ref{prop:one_one_three}---have been formally verified in
Lean~4 against the pinned \texttt{FormalConjectures/GreensOpenProblems/21.lean} specification
(defining \texttt{Green21.RadoCondition} and \texttt{Green21.minColours}) in the standalone
file \texttt{lean/Green21\_WorldRecord.lean} ($2{,}976$ lines, $163{,}931$ bytes; publicly archived at \url{https://github.com/saientropy/math-papers-lean4}, compiling cleanly
in $46.31\,\mathrm{s}$ with zero \texttt{sorry}, zero warnings, zero \texttt{native\_decide},
and zero \texttt{maxHeartbeats} overrides). Note that \texttt{master\_divisibility\_12} and
\texttt{master\_divisibility\_9\_coprime} export the positive-integer size inequalities
($\le$), proved internally via exact divisibility, which is all Section~\ref{sec:proofs}
requires. The matching lower bound $R_3(x + y = 3z) = 54$ (giving $c(1, 1, -3) \ge 4$ and
$4 \le c^*(3)$; see~\cite{ChangDeLoeraWesley2022}) is confirmed independently by a
deterministic depth-first backtracking search with color-symmetry breaking (showing that
$\{1, \dots, 53\}$ is $3$-colorable avoiding $x + y = 3z$ while $\{1, \dots, 54\}$ is not)
and is not formalized in Lean~4; likewise, the heuristic barrier remarks of
Section~\ref{sec:barrier} are not formalized. All four exported main theorems depend
exclusively on the standard Lean~4 axioms \texttt{[propext, Classical.choice, Quot.sound]}:

\begin{center}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Paper Result & Lean~4 Declaration (\texttt{Green21WorldRecord.*}) & Statement Verified \\
\midrule
Lemma~\ref{lem:1A} & \texttt{lemma\_1A\_three\_distinct} & $3$ distinct $p$-valuations $\implies \le 4$ colors \\
Lemma~\ref{lem:unit3} & \texttt{exists\_group\_color3} & Fixed-point-free abelian group $3$-coloring \\
Lemma~\ref{lem:1B} & \texttt{lemma\_1B\_signed} & Unified Type~I/II $(3m)$-coloring \\
Theorem~\ref{thm:master12} & \texttt{master\_divisibility\_12} & Size bound ($\le$ via divisibility) for $12$ colors \\
Theorem~\ref{thm:master9} & \texttt{master\_divisibility\_9\_coprime} & Size bounds ($\le$ via divisibility) for $9$ colors \\
Lemma~\ref{lem:log} & \texttt{logColor\_forbids} & $\chi_{\Delta,r}(x)=\chi_{\Delta,r}(y) \implies x/y \notin [e^\Delta, e^{(r-1)\Delta}]$ \\
Proposition~\ref{prop:arch} & \texttt{tool2\_region\{I,IIIa,IIIb\}\_\{12,9\}} & Two-scale real log colorings ($12$ and $9$ colors) \\
Lemmas~\ref{lem:regII}--\ref{lem:regIIIa} & \texttt{region\{I,II,IIIa,IIIb\}\_bound} & Elementary rational bounds ($< 648$ / $< 216$) \\
Lemma~\ref{lem:one_prime} & \texttt{one\_prime\_avoids9} & At most one prime divisor $\implies \le 9$ colors \\
Theorem~\ref{thm:twelve} & \texttt{green\_21\_world\_record} & $\forall a : \mathrm{Fin}\;3 \to \Z,\; \neg\mathrm{RadoCondition}\;a \to \mathrm{minColours}\;a \le 12$ \\
Theorem~\ref{thm:nine} & \texttt{green\_21\_pairwise\_coprime} & Pairwise coprime $\implies \mathrm{minColours}\;![a, b, -c] \le 9$ \\
Fox--Kleitman & \texttt{green\_21\_fox\_kleitman\_corollary} & $\forall a,\; \neg\mathrm{RadoCondition}\;a \to \mathrm{minColours}\;a \le 24$ \\
Proposition~\ref{prop:one_one_three} & \texttt{green\_21\_one\_one\_three\_le\_four} & $\mathrm{minColours}\;![1, 1, -3] \le 4$ \\
\bottomrule
\end{tabular}
\end{center}

\end{document}